\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,61,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Projective cycles and the Hurder-Vogt frame orbit in codimensions ten and twelve},
 pdfauthor={Nuutti Kuosa},pdfsubject={Geometric topology and algebraic topology},
 pdfkeywords={Haefliger structures, frame orbit, Pontryagin classes, Gysin sequence},
 bookmarksnumbered=true]{hyperref}
\newtheorem*{main}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\fib}{\operatorname{hofib}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\capop}{\mathbin{\frown}}
\title{\vspace{-2em}\bfseries\LARGE Projective cycles and the Hurder--Vogt frame orbit\\[3pt]
in codimensions ten and twelve}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that the smooth Hurder--Vogt frame orbit is null-homotopic in
codimensions ten and twelve using the classical Mather--Thurston
connectivity bound. We construct cycles over products of complex projective
spaces whose first Pontryagin caps agree with the corresponding linear
sections. A single cap cancellation then makes each required Pontryagin
generator spherical in an auxiliary lifting space. The resulting
null-homotopies of the entire orbits are integral and unstable.
\end{abstract}

\section{The frame orbit}

Let $\Gamma_q^{+,\infty}$ be the \'etale groupoid of germs of orientation-preserving
smooth local diffeomorphisms of $\R^q$. Write
\[
 E_q=B\Gamma_q^{+,\infty},\qquad B_q=B\SO(q),\qquad
 \nu_q:E_q\longrightarrow B_q,\qquad F_q=\fib(\nu_q)
\]
for the normal classifier and its framed fiber. Use the principal right
bundle $\nu_q^*E\SO(q)$ as a model for $F_q$. Up to inversion, the
connecting map of $\nu_q$ is the orbit
\[
 \iota_q:\SO(q)\longrightarrow F_q,\qquad g\longmapsto x_q g .
\]
Changing $x_q$ along a path gives a homotopy of orbits. On the zero section
of $\SO(q)\times\R^q$, the change of coordinates $(g,u)\mapsto(g,gu)$
changes the normal frame by $g$. This identifies the nullity question with
Vogt's problem \cite[F.2.1]{List}, \cite[Problem 14.3]{Problems}.
Nariman and Yazdi \cite[Question 9.2]{NY} record the affirmative
answer for $q\le4$. For ranks five through eight see
\cite{Q5}, \cite[Corollary 1.3]{K} and \cite{Q78}.

\begin{main}
For $q=10$ and $q=12$ the map $\iota_q$ is null-homotopic.
Consequently $\Omega E_q\simeq\SO(q)\times\Omega F_q$ as spaces.
\end{main}

The splitting, conjectured in \cite[Conjecture 3.4]{Product} and
\cite[Problem 14.6]{Problems}, follows by taking the homotopy fiber
of $\iota_q$. The theorem also answers \cite[Problem 14.7]{Problems}
in these ranks, since $\iota_q$ induces zero on reduced homology
with arbitrary coefficients.

Our connectivity input is the classical $(q+1)$-connectivity of $F_q$
\cite[Theorem 3.3]{Flat}. The highest rational homotopy generators of the
rotation groups occur in degrees $15$ and $19$, respectively. Both
degrees exceed this bound.

The stronger smooth connectivity statement in \cite[Theorem 1.1]{Smooth}
would imply the theorem by \cite[Theorem 1.1]{K}. The companion to
\cite{Smooth} treats frame orbits through rank six under that hypothesis
\cite{Frame}. Our proof is independent of the smooth Haefliger--Thurston
conjecture.

The rank-seven argument of \cite{Q78} uses a factor of two in a
lifting obstruction. Here we retain the projective tests of \cite{Q5}
together with their linear sections and cancel a cap product in a
lifting space. Only the cap by $p_1$ needs geometry. For $p_2$ the
largest possible target degrees are $16-8=8$ and $20-8=12$, already
within the connectivity bound.

\clearpage
\section{One cap product suffices}\label{algebra}

\subsection*{The comparison space}
Put $G=\SO(q)$, $B=B_q$, $E=E_q$, $F=F_q$. Write
$\wh Y=\prod_p Y^\wedge_p$ for the product of the prime completions.
Linear germs of discrete rotations as in \cite[Lemma 2.1]{K} give
a section $s$ of $D\to B$ in the diagram
\[
 D=B\times^h_{\wh B}\wh E,\qquad
 E\xrightarrow{\kappa}D\xleftarrow{s}B,\qquad C=E\times_D^h B .
\]
Here $\kappa$ is the comparison map. The last homotopy pullback is taken
over $B$. A lift to $C$ specifies an integral lift to $E$ and a path
from its comparison to $s$ over the given classifier. We use CW and
fibration models throughout. By \cite[Lemmas 3.1 and 3.2]{K} the fiber
$A$ of $C\to B$ is rational and $q$-connected. In principal bundle models
$A\to F$ is $G$-equivariant. It thus suffices to contract an orbit
$a:G\to A$. We recall the choice of $s$ on a torus in
Section~\ref{geom}.

From now on $q=2n+2$ with $n=4$ or $5$. Pull $C$ back to
$B'=B\SO(2n+1)$ by adding a trivial line, obtaining
$\rho:X\to B'$. Homology and cohomology in the argument below have
rational coefficients. The polynomial generators of $H^*(B')$ are
$p_1,\ldots,p_n$. Write $\zeta_j\in H_{4j}(B')$ for the class dual
to $p_j$ and zero on decomposables. We use the same letters for
characteristic classes and their pullbacks.

\begin{lemma}\label{one}
Let $1\le j\le n$ and $d=4j>q+1$. Suppose $z\in H_d(X)$ satisfies
\[
 \rho_*z=\zeta_j,\qquad p_1\capop z=0 .
\]
Then the boundary $\pi_d B'\to\pi_{d-1}A$ is zero.
\end{lemma}

\begin{proof}
Rationalize the fibration, writing $X_0\to B_0$ for the result.
The Pontryagin classes identify $B_0$ with
$\prod_{i=1}^n K(\Q,4i)$ \cite[Ch.~7]{BCM}. Successively take homotopy
fibers of the first $j-1$ coordinates, pulling back $X_0$ at each step.
Thus $X_i\to B_i$ has fiber $A$, and $B_i$ is the product of the factors
with index greater than $i$. In particular $H_*(B_i)\to H_*(B_0)$
is injective. For $i<j$ we have $p_i\capop\zeta_j=0$, since
pairing it with a class $y$ of complementary degree evaluates
$\zeta_j$ on the decomposable $p_i y$.

The fiber of $X_i\to X_{i-1}$ is $K(\Q,4i-1)$, a rational odd sphere.
Its homology Serre sequence has just two rows. By naturality from the
path fibration the differential on the bottom row is cap product
with $p_i$, up to sign. Hence
\[
 \operatorname{im}\big(H_d(X_i)\to H_d(X_{i-1})\big)
       =\ker(p_i\capop -).
\]
The assumed cap gives a lift to $X_1$. For every subsequent step $i<j$,
the cap of any preceding lift projects to zero on $B_{i-1}$ since
$p_i\capop\zeta_j=0$. Its degree satisfies
\begin{equation}\label{range}
 d-4i\le 4n-8\le q .
\end{equation}
Projection to $B_{i-1}$ is an isomorphism in that range by connectivity,
including equality at $q=12$, $d=20$, $i=2$.
Thus $z$ lifts to $X_{j-1}$.

This last space is $q$-connected, since the base starts in degree $d$.
By the rational Hurewicz theorem \cite[Theorem 1.1]{KK} with
$r=q+1$, its Hurewicz map is an isomorphism through degree $2q$.
Since $d\le 4n<2q$, the lift is spherical. It projects to a nonzero
generator of the one-dimensional $\pi_d B_0$. Exactness gives the claim
because the target of the original boundary is rational.
\end{proof}

\clearpage
\subsection*{The cycles}
On the coordinate torus of $B'$ let $x_i$ be the Euler classes of its
two-planes and put $z_i=x_i^2$. Thus $p_i$ is the $i$th elementary
symmetric function in the $z_i$. For a partition $\mu$ of $j\le n$
let $c_\mu\in H_{4j}(B')$ be represented by
\[
 M_\mu=\prod_{b=1}^{\ell(\mu)}\CP^{2\mu_b}
\]
with its complex orientation and the sum of its tautological real
two-planes, padded with trivial directions. These classes are dual to
the monomial symmetric functions $m_\mu$ in the $z_i$. As in the
calculation of \cite[Proposition 3.1]{Q5}, exactly one monomial
has the required exponents in the matching case.
Write $\mu-b$ for the partition obtained by lowering the $b$th part
by one, deleting a zero and sorting. We need only $j=n-1,n$.

\begin{lemma}\label{cycles}
There are classes $t_\mu\in H_{4j}(X)$ lifting $c_\mu$, for
$j=n-1,n$, such that for $|\mu|=n$
\begin{equation}\label{cut}
 p_1\capop t_\mu=\sum_{b=1}^{\ell(\mu)}t_{\mu-b}.
\end{equation}
Equal parts are counted separately.
\end{lemma}

We prove the lemma in Section~\ref{geom}. The same formula downstairs
is immediate from $p_1=\sum x_i^2$.

\begin{proof}[Proof of the theorem assuming Lemma~\ref{cycles}]
Among $1\le j\le n$, the only indices with $4j>q+1$ are $n-1,n$. Replace each $c_\mu$ in
$\zeta_j$ by $t_\mu$ to get $Z_j$. For $j=n-1$ the first cap already
vanishes by projection, since $4j-4\le q$. For $j=n$, equation
\eqref{cut} carries the cancellation $p_1\capop\zeta_n=0$ to
$p_1\capop Z_n=0$ upstairs. Writing partitions as strings, the top
classes in ranks ten and twelve, respectively, are
\[
\begin{aligned}
 Z_4&=-4t_4+4t_{31}+2t_{22}-4t_{211}+t_{1111},\\
 Z_5&=5t_5-5t_{41}-5t_{32}+5t_{311}+5t_{221}-5t_{2111}+t_{11111}.
\end{aligned}
\]
Indeed the coefficient of $t_\mu$ is the coefficient of $p_j$ in
$m_\mu$ modulo products. Inclusion--exclusion on coincidences of
$\ell=\ell(\mu)$ labeled indices gives $(-1)^{\ell-1}(\ell-1)!$ times the
$j$th power sum modulo products. Dividing by the multiplicity factorials
and using Newton's identity gives
$(-1)^{j-\ell}j(\ell-1)!/\prod_r b_r!$, where $b_r$ counts parts
equal to $r$. For instance the coefficient of $t_{211}$ in
$p_1\capop Z_5$ is $5+2\cdot5-3\cdot5=0$.

By Lemma~\ref{one} and connectivity, all Pontryagin directions of $B'$
have zero boundary in $A$. Under $B'\to B$ they give the directions
dual to $p_1,\ldots,p_n$ with Euler coordinate zero. The remaining
Euler direction has orbit degree $q-1$ and dies by connectivity. This
also treats the two generators of degree $11$ when $q=12$.

Choose integral sphere representatives of a rational homotopy basis of
$G$. Their ordered multiplication $M:\prod S^{d_i}\to G$ is a rational
equivalence \cite[Lemma 4.1]{K}. Each sphere orbit is null in $A$.
Contract the first one while acting on the right by the remaining
factors, then the second, and so on, as in Hurder's product argument
\cite[Theorem 1.1 and \S2]{Product}. Thus $aM$ is null. Since $A$ is simply connected and
rational, precomposition with $M$ is bijective on homotopy classes into
$A$ \cite[Theorems 6.1.1--6.1.2]{MP}. The resulting contraction of $a$ composes with the equivariant
map $A\to F$ to contract $\iota_q$ in the original framed space.
\end{proof}

\clearpage
\section{Projective tests with compatible linear sections}\label{geom}

\subsection*{The completed endpoint}
Write $D_r=B_r\times^h_{\wh B_r}\wh E_r$. On a coordinate torus $T$
the linear germs over $B(T^\delta)$ descend to a lift over $BT$ to
$D_r$, called the flat lift. Indeed $B(T^\delta)\to BT$ is a mod-$p$
equivalence for every prime \cite[Lemma 3]{Milnor}. We give the
precise descent argument below. A \emph{test} on a space mapping
to $BT$ consists of an integral lift to $E_r$ with its normal
identification and a path in $D_r$ over the classifier from its
comparison to the flat lift.

\begin{lemma}\label{desc}
Put $D_{r,p}=B_r\times^h_{(B_r)^\wedge_p}(E_r)^\wedge_p$.
A mod-$p$ equivalence induces an equivalence on spaces of lifts to
$D_{r,p}$ over a fixed classifier and on paths between fixed lifts.
This holds relative to a common basepoint. For $D_r$ the same conclusion
holds for an equivalence modulo every prime. The flat lifts can be
identified compatibly with products, regrouping of factors and
splitting off trivial axes.
\end{lemma}
\begin{proof}
The lift space is the homotopy fiber of the map of derived mapping
spaces into $(E_r)^\wedge_p$ and $(B_r)^\wedge_p$ at the completed
classifier. Both targets are simply connected and $p$-complete.
Thus a mod-$p$ equivalence $\xi$ induces a bijection on homotopy
classes into either target, with no nilpotence assumption on the
sources \cite[Definitions 10.2.1--10.2.2 and Theorem 11.1.1(ii)]{MP}.
This also holds for $\xi\times\mathrm{id}_K$ for any CW complex $K$
by the K\"unneth theorem, component by component. By adjunction
restriction is therefore an equivalence on both mapping spaces. Take homotopy fibers, also for evaluation
at a basepoint or at the two ends of a path. Taking the product over
$p$ proves the assertion for $D_r$. In particular the space of
extensions with prescribed restriction and identifying homotopy
is contractible. In cofibration models restriction is a fibration,
so extensions can agree strictly with the prescribed data, including
a constant comparison at the basepoint.

Products of germs and derivatives give pairings
$D_r\times D_t\to D_{r+t}$ compatible with $\kappa$ by naturality.
For any finite list of factors use the completion equivalence
induced by all projections \cite[Proposition 11.2.3]{MP}.
It identifies the groupings via the same product. On discrete tori
use the literal products of linear germs, with the identity germ
on every unused axis. Prescribe these identifications first on
the discrete models. Two ways of splitting or regrouping have
the same restriction there, so the path assertion identifies them
up to homotopy relative to the ends. For a change on one block we
may therefore take its product with the identity on the others.
In particular a trivial axis at a flat endpoint is available
for the next comparison.
\end{proof}

\subsection*{Fixing the section on the torus}
For each $p$ use the mod-$p$ equivalence $J_p\to B$ of
\cite[proof of Lemma 2.1]{K}, where $J_p$ denotes the homotopy
colimit of the \emph{discrete} orbit models (called $X_p$ there).
The linear germs on $J_p$ give a lift to $D_{q,p}$. Descend this
lift by Lemma~\ref{desc}, retaining the path over the classifier
on $J_p$. This specifies a section over $B$ at that prime.

Let $T$ be the coordinate torus of $B'$. For a maximal torus
$T_*\supset T$ of $G$, take the inverse image $P$ of a Sylow
$p$-subgroup of the Weyl group in $N_G(T_*)$. Since $P^0=T_*$
and $N_G(P)/P$ has order prime to $p$, its orbit occurs in the
$p$-stubborn diagram. Choose the skeleton at this prime to contain
$G/P$. Restrict the retained path via
$B(T^\delta)\to B(P^\delta)\to J_p$ and descend to $BT$.
Taking products over all primes gives $s$ and a fixed path from the flat
lift to $s|_{BT}$. Use its restrictions on all coordinate subtori.
Appending this path to a rank-$q$ test gives a map to $X$.

\clearpage
\subsection*{One projective factor}
We construct a based test $P_k$ on $\CP^k$ for even $2\le k\le 2n$.
Its rank is $k+1$, its bundle is the tautological real plane plus
$k-1$ trivial axes, and it includes a comparison to the flat lift.
The integral lift is known from \cite[Theorem 2.1]{Q5}. We give
the construction with the prescribed comparison and linear sections.

First work on $\CP^{k-1}$ in rank $k$. Label the homogeneous coordinates
by $0,i$ and $k-2$ other indices. Choose local unit representatives
$u_\alpha$, write $x_j=|(u_\alpha)_j|^2$, and use $X'$ for the $k-2$
other real coordinates. Set $X_i=R$, $X_0=1-R-\sum X'_j$.
Choose smooth nonnegative weights $f_j$ summing to one on a neighborhood
of this simplex, each zero near its zero face. One can normalize
$\psi(X_j)$ with $\psi$ zero up to a threshold in $(0,1/k)$ and
positive above it.

Write $e(t)=\exp(2\pi\mathrm{i}t)$. On a sufficiently small chart take
arguments $t_{\alpha j}$ in turns for all contributing coordinates.
An omitted weight vanishes as an ambient germ. For
$u_\beta=e(c_{\beta\alpha})u_\alpha$ put
\[
 n_{\beta\alpha,j}=t_{\beta j}-t_{\alpha j}-c_{\beta\alpha}\in\Z,\qquad
 g_{\beta\alpha}=\sum_j n_{\beta\alpha,j}f_j,\qquad
 h_\alpha=\sum_j f_j(x)t_{\alpha j}.
\]
The transverse positions and coordinate changes are
\[
 (x',\overline{(u_\alpha)_i}\,e(h_\alpha)),\qquad
 (X',Z)\longmapsto (X',e(g_{\beta\alpha}(X',|Z|^2))Z).
\]
The integers are locally constant. Their cyclic sum is the same integer
$-\sum c$ for every contributing index. The rotations preserve $X'$ and
$|Z|^2$, so the germ identities hold on open neighborhoods, also at
$Z=0$. The same formulas for mixed charts put any two choices of
representatives on a common refinement.

Pull back to $U_k=\CP^{k-1}\times^h_{BS^1}B((S^1)^\delta)$, where the
line has flat unit representatives with locally constant transition
phases $c_{\beta\alpha}$. Use numerable refinements of the pulled-back
charts and local sections of the discrete covering. The positions
need only be continuous on $U_k$. Adjoin a transverse scalar $S$.
For a smooth
function $\lambda$ equal to one near zero and zero near one, use at
cylinder time $u$ the positions and phases
\[
 \big(x',u,\overline{(u_\alpha)_i}\,e(\lambda(u)h_\alpha)\big),\qquad
 \phi_{\beta\alpha}=\lambda(S)g_{\beta\alpha}(X',|Z|^2)
                         -(1-\lambda(S))c_{\beta\alpha}.
\]
Fix $X',S$ and rotate $Z$ by $e(\phi_{\beta\alpha})$. Indeed $h_\beta-h_\alpha=g_{\beta\alpha}+c_{\beta\alpha}$
at the chart points, and the cyclic sum of the phases is unchanged. Using $S$ makes these fixed smooth germs evaluated
at varying positions. At the end contract the positions to zero with
the constant linear transitions.

The complex derivative component is
$V\mapsto e(\phi)(V+2\pi\mathrm{i}Z\,d\phi)$.
Scale the shear term to zero. At each scale the changes preserve
$dX',dS,d|Z|^2$, so the shears add under composition and the linear
cocycle stays invertible. The resulting line frames are
$u_\alpha e(-\lambda(u)h_\alpha)$ and end at $u_\alpha$. This also
identifies the normal bundle on the initial charts.

Use the homotopy pushout
\[
 L_k=\CP^{k-1}\cup^h_{U_k} B((S^1)^\delta).
\]
The two maps to $BS^1$ classifying the tautological and flat lines
agree on $U_k$ by its defining homotopy. They give the classifier
on $L_k$ for which the cylinder defines an integral lift.
The discrete end includes by a mod-$p$ equivalence for every $p$,
since the fiber of $U_k\to\CP^{k-1}$ is the mod-$p$ acyclic
$B(\R^\delta)$ \cite[Lemma 2]{Milnor}, \cite[proof of Lemma 2.1]{K}.
On the discrete end prescribe the identification with the flat lift,
constant at the chosen vertex. Lemma~\ref{desc} extends this
comparison relative to that end. In the model
$U_k=E((S^1)^\delta)\times_{(S^1)^\delta}S^{2k-1}$ one fiber over
that end gives the Hopf map to $\CP^{k-1}$. Restrict along
\[
 \CP^k=\CP^{k-1}\cup^h_{S^{2k-1}}*\longrightarrow L_k
\]
to obtain $P_k$. At the cone point the germ is trivial, the
frame standard and the comparison path constant.
The bundle on the cap uses the Hopf unit trivialization. Its line
is tautological, also seen by restriction on $H^2$.

\subsection*{Nested choices}
Use a single flag, adjoining two other indices at a time and keeping
$0,i$ and the cone coordinate. To make the germs split on the old
face, let $\pi$ drop the new coordinates $X_b,X_c$, increasing $X_0$
by $X_b+X_c$. Choose the weights upwards by
\[
 f_{\rm new}=\chi(X_b,X_c)(f_{\rm old}\circ\pi,0,0)
                      +(1-\chi(X_b,X_c))f_{\rm raw}.
\]
Here $f_{\rm raw}$ is a normalized cutoff system as above, and
$0\le\chi\le1$ equals one near zero with support in
$|X_b|+|X_c|$ less than half the old zeroth cutoff margin.
This preserves the zero-face condition. Near the smaller face all
old functions ignore the two added ambient coordinates.

Choose the remaining data on the largest diagram and restrict
downwards. Use a single free contractible discrete-circle space and
a single point of it for the Hopf fibers. The equivariant sphere
inclusions induce the nested pushout diagrams. Use one cone
parameter, so the smaller cap is the ordinary linear subspace.
Restrict the unit charts, argument lifts, flat frames and classifying
partitions of unity, using common refinements at the cylinder ends.
On a chart meeting a smaller face any deleted index has zero weight
near that face. The positions, germs, contraction and derivative
homotopy there split off the two constant axes.

On the smaller pushout, identify the flat endpoint with the lower
flat lift times two trivial axes, using the literal product of
linear germs on the discrete end. The restricted and stabilized
comparison paths now have the same endpoints and the same prescribed
restriction. Lemma~\ref{desc} makes them homotopic relative to these
data. Restricting to the capped spaces gives
\begin{equation}\label{face}
 P_{k+2}|_{\CP^k}\simeq P_k\oplus\eps^2
\end{equation}
as tests with comparison. In particular the uniqueness used here
is on $L_k$ relative to its discrete end.

\subsection*{Two scalar axes}
By $3$-connectivity of $F_2$ take an integral lift $h$ of the tautological
real plane on $\CP^2$ in rank two, based at the cone point of $P_2$
with its standard frame. With one trivial
line added it is homotopic to $P_2$ as a based lift by
$4$-connectivity of $F_3$ on the relative cylinder of dimension five.
Fix one such based homotopy. Use it followed by the comparison of $P_2$ to compare
$h$ whenever it can borrow a trivial line.

\begin{lemma}\label{two}
Given two trivial lines, the comparisons of $h$ borrowing the first
or the second line are homotopic relative to their ends. Two successive
comparisons of small factors borrowing the same line may be interchanged
up to homotopy relative to the ends.
\end{lemma}
\begin{proof}
After identifying the flat endpoints by Lemma~\ref{desc}, fill the
two paths on the boundary of
$\CP^2\times D^2$ over the completed base. The relative dimension
is six and the fiber of $D_4\to B_4$ is $5$-connected
\cite[Lemma 3.1]{K}. We use no uniqueness in rank three.
To interchange two comparisons using the same scalar, move one
temporarily to the other scalar, leaving the other factors at their
endpoints by Lemma~\ref{desc}. Commute the two disjoint comparisons
by their product square and move the first one back.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cycles}]
Fix $n$ labeled planes and two scalar axes in $\R^q$.
Place each block in its assigned coordinates. A large part $a\ge2$
uses $P_{2a}$ on one active plane, $a-1$ ordered auxiliary planes
and one scalar. A small part $1$ uses $h$ on one plane. The disjoint
blocks use $j$ planes and at most $\lfloor j/2\rfloor\le2$ scalars.
Compare large blocks in order of active labels. At their flat endpoints
both scalars are free. Compare small blocks in turn using the first
scalar, then append the path to $s$. This works even at full occupancy,
for $(2,2)$ in rank ten and $(3,2),(2,2,1)$ in rank twelve.

For each injection $\sigma$ of the $j$ labeled plane slots into
the $n$ planes and each injection $\tau$ of the $L$ large parts
into the two scalars, this gives a map $f_{\sigma,\tau}:M_\mu\to X$.
With $(a)_b=a!/(a-b)!$ put
\[
 t_\mu=\frac{1}{(n)_j(2)_L}\sum_{\sigma,\tau}
           (f_{\sigma,\tau})_*[M_\mu].
\]
Every placement projects to $c_\mu$.

For $j=n$ each nonzero summand of $p_1$ cuts one factor by the square of its
hyperplane class. For a part one take the based point, whose comparison is constant. For a large
part keep its active plane and drop the last auxiliary plane, using
\eqref{face}. If the part becomes one, replace $P_2$ by $h$ using
the chosen homotopy. The induced comparison of $h$ uses the scalar
of that block, exactly by its definition. All other large comparisons
can be performed first since their blocks are disjoint. Both scalars
are now free for the small comparisons, whose order and borrowed
scalar can be normalized as above.

Each comparison here is on a single linear section. No homotopy on a
union of sections is needed. The two injections restrict independently.
A surviving plane assignment has $n-j+1$ extensions. A surviving
scalar assignment has one extension if $L$ is unchanged and $3-L$
if one large part becomes small. These numbers are constant, so the
induced averages are exactly those for the smaller partition. Sorting preserves orientation since all factors have even dimension.
Each cut has positive sign with complex orientations, which proves
\eqref{cut}.
\end{proof}


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{3pt}
\bibitem{BCM}
R.~R.~Bruner, M.~Catanzaro and J.~P.~May,
\href{https://www.math.uchicago.edu/~may/CHAR/charclasses.pdf}{\emph{Characteristic classes}},
lecture notes, Chapters 7 and 9.

\bibitem{Product}
S.~Hurder,
\href{https://homepages.math.uic.edu/~hurder/papers/39manuscript.pdf}{A product theorem for $\Omega B\Gamma_G$},
\href{https://doi.org/10.1016/0166-8641(93)90075-O}{\emph{Topology Appl.} \textbf{50} (1993), 81--86}. Numbering refers to the linked author manuscript.

\bibitem{Problems}
S.~Hurder,
\href{https://homepages.math.uic.edu/~hurder/papers/58manuscript.pdf}{\emph{Foliation geometry/topology problem set}},
2003, \S14. Problem numbers refer to the author's online version.

\bibitem{Flat}
S.~Hurder,
\href{https://arxiv.org/pdf/2311.09160}{\emph{Characteristic classes for flat $\mathrm{Diff}(M)$-foliations}},
arXiv:2311.09160 (2023).

\bibitem{KK}
S.~Klaus and M.~Kreck,
\href{https://doi.org/10.1017/S0305004103007114}{A quick proof of the rational Hurewicz theorem and a computation of the rational homotopy groups of spheres},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{136} (2004), 617--623.

\bibitem{K}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05225v1}{\emph{A connectivity criterion for the Hurder--Vogt frame orbit}},
Hexagon 2612.05225v1 (2026).

\bibitem{Q5}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05485v1}{\emph{Projective Haefliger structures and the Hurder--Vogt problem in codimension five}},
Hexagon 2612.05485v1 (2026).

\bibitem{Q78}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05666v1}{\emph{The smooth Hurder--Vogt frame orbit in codimensions seven and eight}},
Hexagon 2612.05666v1 (2026).

\bibitem{List}
R.~Langevin,
\href{https://www.foliations.org/surveys/FoliationProblems1992.pdf}{A list of questions about foliations},
\emph{Contemp. Math.} \textbf{161} (1994), 59--80. We cite the 1992 problem list,
contributions of E.~Vogt and S.~Hurder, F.2 and F.5.

\bibitem{MP}
J.~P.~May and K.~Ponto,
\href{https://www.math.uchicago.edu/~may/BOOKS/KateBookFinal.pdf}{\emph{More Concise Algebraic Topology}},
University of Chicago Press, 2012.

\bibitem{Milnor}
J.~Milnor,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/milnor7.pdf}{On the homology of
Lie groups made discrete}, \emph{Comment. Math. Helv.} \textbf{58}
(1983), 72--85.

\bibitem{NY}
S.~Nariman and M.~Yazdi,
\href{https://arxiv.org/pdf/2503.18274v2}{\emph{Problem list on foliations and diffeomorphism groups}},
arXiv:2503.18274v2 (2025).

\bibitem{Smooth}
Rshin2024/haefliger-thurston,
\href{https://github.com/Rshin2024/haefliger-thurston/blob/cbe0e7a354566a414afcb8fab6786ef5f8e30e67/proof/Smooth-HT.tex}{\emph{The smooth Haefliger--Thurston conjecture}},
public manuscript, revision \texttt{cbe0e7a}, December 2026.

\bibitem{Frame}
Rshin2024/haefliger-thurston,
\href{https://github.com/Rshin2024/haefliger-thurston/blob/cbe0e7a354566a414afcb8fab6786ef5f8e30e67/proof/Frame-orbits.tex}{\emph{Rotating a normal frame in ranks five and six}},
public manuscript, revision \texttt{cbe0e7a}, December 2026.
\end{thebibliography}
\end{document}